\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Universal optimality of binary subcubes of codimensions three and four},
 pdfauthor={David LaPierre},pdfsubject={Extremal combinatorics},
 pdfkeywords={Hamming distance, universal optimality, binary subcube, noise stability, Fourier weight}}
\makeatletter
\def\ps@articlehead{%
 \def\@oddhead{\small\itshape Universal optimality of binary subcubes\hfil
 \normalfont\small David LaPierre}%
 \let\@evenhead\@oddhead
 \def\@oddfoot{\hfil\small\thepage\hfil}%
 \let\@evenfoot\@oddfoot}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\en}{\mathcal E}
\newcommand{\Cubes}{\mathcal C}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\wh}{\widehat}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Bin}{Bin}
\DeclareMathOperator{\Bern}{Bern}
\title{\vspace{-1.6em}Universal optimality of binary subcubes\\of codimensions three and four}
\author{David LaPierre\\[-1pt]
\small ORCID \href{https://orcid.org/0009-0008-7307-922X}{0009-0008-7307-922X}}
\date{22 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Among subsets of the binary cube of density $1/8$ or $1/16$,
coordinate subcubes maximize the average of every completely monotone
function of pairwise Hamming distance. This proves Conjecture~1 of
Ajjanagadde. We characterize equality and bound the distance to a
subcube by the energy deficit divided by the gap between the first
two nonconstant Walsh multipliers. The constant is independent of
dimension and of the potential. In particular, we obtain sharp noise
stability at every correlation strictly between zero and one. The proof uses the
Rademacher inequalities of Fang and Huang and of Koegler. At density
$1/16$ we also need a second-level Fourier estimate. We prove it
by bounding the characteristic function of a quadratic form in
independent signs, with two finite rational verifications.
\end{abstract}

\section{The extremal problem}

Let $\mu$ be uniform measure on $\Omega_n=\{-1,1\}^n$ and let
$d_H$ denote Hamming distance. A coordinate subcube of codimension $d$
is obtained by prescribing values on $d$ coordinates. Write
$\Cubes_d$ for the family of these subcubes. For a nonempty
$A\subseteq\Omega_n$ and a potential $h:\{0,\ldots,n\}\to\R$, set
\[
 \en_h(A)=\frac{1}{|A|^2}\sum_{x,y\in A} h(d_H(x,y)).
\]
The sum includes the diagonal, whose contribution is fixed by $|A|$.
The potential is \emph{completely monotone} if
$(-1)^j\Delta^j h(s)\ge 0$ for $j,s\ge0$ with $j+s\le n$,
where $\Delta h(s)=h(s+1)-h(s)$.

\begin{theorem}\label{thm:main}
Let $d\in\{3,4\}$, $n\ge d$ and $\mu(A)=p=2^{-d}$. If $h$ is
completely monotone, then
\begin{equation}\label{eq:main}
 \en_h(A)\le \E h(Z),\qquad Z\sim\Bin(n-d,1/2).
\end{equation}
Every $C\in\Cubes_d$ attains equality. If $h$ is nonconstant on
$\{1,\ldots,n\}$, these are the only maximizers. Otherwise all sets
of the prescribed size attain equality.
\end{theorem}

For example, at density $1/16$ a single set obtained by fixing four
bits simultaneously minimizes mean distance and maximizes the
probability of remaining in the set under independent bit flips
of any common probability below $1/2$. The first assertion follows
by taking $h(s)=n-s$. The second uses an exponential potential.

Ajjanagadde \cite[Conjecture~1, pp.~70--71]{Aj}
uses the equivalent convention of minimizing the negative potential.
His Theorem~2 includes densities $1/2$ and $1/4$. Theorem~\ref{thm:main}
settles the two cases of his conjecture. At density $1/32$ even
mean distance admits a counterexample in dimension $19$
\cite[Remark~4]{Aj}. There is a wider question for nondecreasing
concave costs \cite[Question~3.2]{FH}. Our proof requires additional
conditions on the Walsh multipliers and leaves the general question
open.

Fang and Huang \cite{FH} proved the sharp mean-distance inequality at
density $1/8$. Koegler \cite{K} proved the corresponding inequality at
$1/16$ and obtained stability estimates at both densities.
Henry \cite{H} also gives a proof of the Rademacher inequality for
$1/16$. Mean distance determines precisely the first-level Fourier
weight. Our proof uses the Rademacher inequalities on a set from
which antipodal pairs have been removed. The resulting gain on the
first level controls the change in the total odd Fourier weight.
In codimension four a second obstacle remains, since the even weight
can move from level four to level two. We bound this movement using
a quadratic characteristic function.

\subsection{Stability and noise}

Let $\lambda_j(h)$ be the eigenvalue on Walsh characters of degree $j$
of the operator
\[
   T_h f(x)=2^{-n}\sum_{y\in\Omega_n} h(d_H(x,y)) f(y).
\]
Write $L(h)=\lambda_1(h)-\lambda_2(h)$ and
$\mathcal D_h(A)=\en_h(C)-\en_h(A)$ for any $C\in\Cubes_d$.

\begin{theorem}\label{thm:stab}
In the setting of Theorem~\ref{thm:main}, if $h$ is nonconstant
off the diagonal, then $L(h)>0$ and
\begin{equation}\label{eq:stab}
 \min_{C\in\Cubes_d}\frac{|A\triangle C|}{|A|}
 \le K_d\,\frac{\mathcal D_h(A)}{L(h)}.
\end{equation}
One may take $K_3=30508$ and $K_4=554$.
\end{theorem}

\begin{corollary}\label{cor:noise}
Let $X$ be uniform on $\Omega_n$, and obtain $Y$ by flipping its bits
independently with probability $(1-\rho)/2$, $0<\rho<1$. For sets
$A,B$ of measure $p=2^{-d}$ with $d\in\{3,4\}$,
\[
 \Pr(X\in A,\ Y\in B)\le p^2(1+\rho)^d.
\]
Equality holds exactly when $A=B\in\Cubes_d$. For $B=A$, the right
side of \eqref{eq:stab} becomes
\[
 K_d\,\frac{p^2(1+\rho)^d-\Pr(X\in A,\ Y\in A)}
                  {p^2\rho(1-\rho)}.
\]
\end{corollary}
\begin{proof}
Use $h(s)=(1+\rho)^{n-s}(1-\rho)^s$. This sequence is completely
monotone by the geometric progression formula. The operator $T_h$
is conditional expectation under the noise process, with eigenvalues
$\rho^j$ by independence. Thus $p^2\en_h(A)$ is the joint probability
for $B=A$. For two sets apply Cauchy--Schwarz in the inner product
$\langle f,T_h g\rangle$. All eigenvalues are positive, so equality
requires proportional indicators, hence equal sets.
\end{proof}

The joint bound also holds for two conditionally independent private
randomizations, each based on its own input, with the same output
probability $p=2^{-d}$ and $n\ge d$. Indeed, every function into
$[0,1]$ of mean $p$ is
a convex combination of indicators of that mean. At a vertex of
the defining polytope at most one entry can be fractional, and
$2^np$ is an integer. Bilinearity gives the claim, with equality
only for the same fixed subcube on both sides.

\paragraph{A common subcube for two near maximizers.}
There is also a dimension-free stability bound for the preceding
randomized comparison. Write $f,g$ for the two probabilities as
functions of their own inputs and put
\[
 \eta=\frac{p^2(1+\rho)^d-\E f(X)g(Y)}{p^2\rho(1-\rho)} .
\]
With norms under uniform measure, there is a \emph{single}
$C\in\Cubes_d$ such that
\[
 \frac{\|f-\ind_C\|_1+\|g-\ind_C\|_1}{p}
 \le \left(2K_d+\frac{36(K_d+1)}p\right)\eta .
\]
To see this, decompose $f,g$ independently as random indicators
$U,V$ of the given measure. Let $C_U,C_V$ be nearest subcubes and
write $D(U)=\|U-\ind_{C_U}\|_1$, with the analogous convention for
$V$. Write $T$ for the noise operator and $P_1$ for the orthogonal
projection onto level one. Twice the joint deficit for $U,V$ equals
the sum of their two individual deficits plus
$\langle U-V,T(U-V)\rangle$. Taking expectations and applying
Theorem~\ref{thm:stab} gives
\[
 \E[D(U)+D(V)]\le2pK_d\eta,\qquad
 \E\|P_1(U-V)\|_2^2\le2p^2(1-\rho)\eta .
\]
Two distinct subcubes differ in some singleton coefficient by at
least $p$. Their indicators have distance at most $2p$ in $L^1$.
The squared triangle inequality with three terms, and
$\|U-\ind_{C_U}\|_2^2=D(U)$, now give
\[
 \E\|\ind_{C_U}-\ind_{C_V}\|_1
 \le\frac6p\E\big[D(U)+D(V)+\|P_1(U-V)\|_2^2\big]
 \le12(K_d+1)\eta .
\]
Choose the candidate $C$ by drawing an independent copy of $C_U$.
To compare $f$ with its indicator, pass from $U$ through $C_U$ and
$C_V$ to $C$. For $g$ pass from $V$ through $C_V$ to $C$.
Convexity of the norm gives the stated bound on average, hence for
some choice of $C$.

In the language of binary hashing, Gordon, Miller and Ostapenko
\cite[Theorem~1]{GMO} proved optimality for sufficiently small flip
probabilities depending on the size of the set. Salehi and Shirani
\cite[Theorem~4(i)]{SS} proposed lexicographic optimality for general
pairs of biases. As Kang \cite{Kang} observes, this general assertion
fails. For instance, on three bits take $A=\{000\}$ and replace
the lexicographic half cube $\{000,001,010,011\}$ by
$\{000,001,010,100\}$. The joint probability increases by
$\rho(1-\rho^2)/32$, by subtracting the contributions of the two
exchanged words. Corollary~\ref{cor:noise} concerns equal biases.

\section{Antipodal pairs and the first two levels}

Throughout Sections 2--4 we take $d\in\{3,4\}$, $n\ge d$ and
$\mu(A)=p=2^{-d}$ unless otherwise specified.

For $S\subseteq[n]$ write $\chi_S(x)=\prod_{i\in S}x_i$ and
$\wh f(S)=\E f(X)\chi_S(X)$ with $X$ uniform. Put
\[
 W_j(A)=\sum_{|S|=j}\wh{\ind_A}(S)^2,\qquad
 D=\mu(A\cap(-A)),\qquad \delta=dp^2-W_1(A).
\]
For a subcube $C\in\Cubes_d$, $W_j(C)=\binom dj p^2$ by expanding
the product of its coordinate indicators. For any $A$ of measure $p$,
Parseval applied to $\ind_A$ and its reflection gives
\begin{equation}\label{eq:parity}
 W_0(A)=p^2,\qquad
 \sum_{j\ {\rm odd}} W_j(A)=\frac{p-D}{2},\qquad
 \sum_{j\ {\rm even}} W_j(A)=\frac{p+D}{2}.
\end{equation}
The set $A$ is increasing if membership is preserved on changing
any coordinate from $-1$ to $1$.

\begin{lemma}\label{lem:first}
For $d=3$ and arbitrary $A$, or $d=4$ and increasing $A$,
\[
             \delta\ge D/3.
\]
In either case $\delta=0$ forces $A\in\Cubes_d$.
\end{lemma}
\begin{proof}
For independent uniform signs $X_i$ and real $c_i$ with
$\sum_i c_i^2=d$ and $|c_i|\le1$, the estimates we use are
\begin{equation}\label{eq:rad}
 \E\left(\left|\sum_i c_iX_i\right|-(d-1)\right)_+\le 2p.
\end{equation}
Here $t_+=\max(t,0)$. Equality requires exactly $d$ coefficients of
modulus one. These are \cite[Lemma~2.4]{FH} for $d=3$ and
\cite[Theorem~1.2]{K} for $d=4$.

Write $B=A\setminus(-A)$ and $q=p-D$. The removed part is even,
so $W=W_1(B)=W_1(A)$. For $d=3$ we use $D\le p$. For $d=4$ we have
$D\le p^2$ because $A$ is increasing and $-A$ decreasing.
Indeed, by induction conditional on one bit their intersection
probability is bounded by the average of the products of the two
conditional probabilities. Opposite monotonicity bounds this average
by the product of the averages.

If $W\le d q^2$, then $\sqrt{dW}\le dq\le dp-(d-1)D$.
When $W\ge d q^2$ and $W>0$, set
$c_i=\sqrt{d/W}\,\wh{\ind_B}(\{i\})$. These coefficients satisfy
the hypotheses of \eqref{eq:rad}, since each Fourier coefficient has
modulus at most $q$. For $Z=\sum c_iX_i$, symmetry gives
\[
 \sqrt{dW}=\E\ind_B Z
 \le (d-1)q+\E(Z-(d-1))_+
 \le dp-(d-1)D.
\]
Thus in both branches squaring yields
\[
 \delta\ge \left(2(d-1)p-\frac{(d-1)^2}{d}D\right)D\ge D/3.
\]
If $\delta=0$ then $D=0$ and the second argument applies with
equality. The $d$ coefficients of modulus one correspond to
$|\wh{\ind_A}(\{i\})|=p$, fixing those coordinates on $A$.
Its size forces equality with the resulting subcube.
\end{proof}

A related first-level bound of Ky \cite[Eq.~(3.3)]{Ky} gives
$W_1(B)\le3q/8$ for $q\le1/8$, which also yields the required
deficit in codimension three.

We isolate the analytic estimate needed for the second level.
Its proof occupies Sections~\ref{sec:quadratic}--\ref{sec:small}.

\begin{lemma}\label{lem:quadratic}
Let $b_{ij}=b_{ji}$ be real for $i\ne j$ on a finite index set,
and suppose
\[
 |b_{ij}|\le1,\qquad
 V=\sum_{i<j}b_{ij}^2\ge6,\qquad
 \sum_i\max_{j\ne i} b_{ij}^2\le4.
\]
For $Q(X)=\sum_{i<j}b_{ij}X_iX_j$ in independent uniform signs,
\begin{equation}\label{eq:cf}
              |\E e^{\ii\pi Q/4}|\le1/\sqrt2 .
\end{equation}
\end{lemma}

\begin{proposition}\label{prop:second}
If $p=1/16$ and $A$ is increasing, then
$W_2(A)\le6p^2+D/2$.
\end{proposition}
\begin{proof}
Take $a_i=\wh{\ind_A}(\{i\})/p$ and
$b_{ij}=\wh{\ind_A}(\{i,j\})/p$. The difference of the two
sections in direction $i$, divided by $2p$, is nonnegative.
Its mean is $a_i$ and its correlation with $X_j$ is $b_{ij}$.
Thus $|b_{ij}|\le a_i\le1$, and $\sum a_i^2\le4$ by
Lemma~\ref{lem:first}. We may assume $V=W_2(A)/p^2\ge6$, so
Lemma~\ref{lem:quadratic} applies.

The even function $8(\ind_A(X)+\ind_A(-X))$ has constant term
one and quadratic part $Q$. Its residual
$G=8(\ind_A(X)+\ind_A(-X))-1-Q$ satisfies
\[
 \E G^2=128(p+D)-1-V=7+128D-V.
\]
Since $G+1+Q$ takes values in $8\Z$, \eqref{eq:cf} gives
$\E\cos(\pi G/4)\le1/\sqrt2$. The function
$z\mapsto(\arccos z)^2$ is decreasing and convex on $[-1,1]$,
as $\sin t-t\cos t\ge0$ for $0\le t\le\pi$. Jensen's inequality
and $\arccos(\cos t)\le|t|$ give
\[
 \frac{\pi^2}{16}\E G^2\ge
 \bigl(\arccos(\E\cos(\pi G/4))\bigr)^2\ge\frac{\pi^2}{16}.
\]
Now $V\le6+128D$, as claimed.
\end{proof}

\section{A spectral criterion and the equality cases}

For a radial potential, translation on the sign cube and permutation
of coordinates give
\[
 \lambda_j=\E h(d_H(X,\boldsymbol 1))\chi_S(X)\quad (|S|=j),
 \qquad
 p^2\en_h(A)=\sum_{j=0}^n\lambda_j W_j(A).
\]
Indeed $T_h\chi_S(x)$ equals $\chi_S(x)$ times the displayed
expectation, by substituting $y_i=x_iX_i$. The following criterion
only compares the higher multipliers with the first multipliers
of the same parity.

\begin{proposition}\label{prop:cone}
Suppose that
\begin{align}
 &\lambda_1-\lambda_2\ge\lambda_2-\lambda_3\ge0,\qquad
   \lambda_j\le\lambda_3\quad(j\ge3\text{ odd}).\label{eq:odd}
\end{align}
For $d=3$ suppose also that $\lambda_j\le\lambda_2$ for even
$j\ge2$. For $d=4$ suppose instead that $h$ is nonincreasing,
$\lambda_2\ge\lambda_4$, and $\lambda_j\le\lambda_4$ for even
$j\ge4$. In codimension three put $A'=A$. In codimension four
let $A'$ be an increasing compression of $A$. Then
\begin{equation}\label{eq:gap}
 p^2\mathcal D_h(A)\ge
       \tfrac12 L(h)\bigl(dp^2-W_1(A')\bigr)\ge0 .
\end{equation}
If $L(h)>0$, equality in \eqref{eq:main} forces a subcube in
codimension three and also in codimension four if $h(1)>h(2)$.
\end{proposition}
\begin{proof}
In direction $i$ move each singleton fiber to its $+1$ endpoint.
The total contribution of pairs involving a full fiber is unchanged.
Between singleton fibers the distance can only decrease.
Consequently $\en_h$ cannot decrease for a nonincreasing $h$.
The two new sections are the union and intersection of the old ones,
so earlier monotonicities persist. One pass through the coordinates
gives the required $A'$.

Use $D$ and $\delta$ for $A'$ in this proof. By \eqref{eq:parity}
the total odd weight differs from that of a subcube by $-D/2$,
and the total even weight by $D/2$. Bound all odd multipliers
above level one by $\lambda_3$. The resulting upper bound on the
odd contribution is exact for a subcube, and the excess over that
subcube is at most
\[
 -(\lambda_1-\lambda_3)\delta-\lambda_3 D/2.
\]
For $d=3$ the even contribution has excess at most $\lambda_2D/2$.
For $d=4$ we keep level two separate, bounding the higher even
multipliers by $\lambda_4$. By Proposition~\ref{prop:second} the
excess is at most
\[
  (\lambda_2-\lambda_4)(W_2(A')-6p^2)+\lambda_4 D/2
    \le\lambda_2D/2.
\]
Adding and using $D\le3\delta$ yields
\[
 p^2\mathcal D_h(A)
 \ge L(h)\delta+(\lambda_2-\lambda_3)(\delta-D/2)
 \ge \tfrac12 L(h)\delta.
\]
If $L(h)>0$, a maximizing $A'$ is a subcube by Lemma~\ref{lem:first}.
Reverse each compression in turn. When the output subcube is free in
the compressed coordinate, every fiber is empty or full. Otherwise
the nonempty fibers are singletons over a connected subcube. If two
original signs differed, some adjacent base points had opposite
signs. Their distance changed from two to one, a strict gain when
$h(1)>h(2)$. Thus the original signs agreed, and the preceding set
was also a subcube.
\end{proof}

\paragraph{A wider spectral criterion.}
Keep the parity bounds in Proposition~\ref{prop:cone}, but drop the
two inequalities between successive differences in~\eqref{eq:odd}.
Before the last estimate the same proof gives
\[
 p^2\mathcal D_h(A)\ge
  (\lambda_1-\lambda_3)\delta-(\lambda_2-\lambda_3)D/2.
\]
The proof of Lemma~\ref{lem:first} gives $D\le2k\delta$, where
$k=3/2$ for $d=3$ without compression. For an increasing $A'$ we
can use $D\le p^2$ in that proof in either dimension. This gives
$\delta\ge23D/48$ for $d=3$ and $\delta\ge375D/1024$ for $d=4$,
so we may take $k=24/23$ and $512/375$, respectively. When using
compression we require $h$ nonincreasing. Thus a sufficient condition
for optimality is
\[
 B=\lambda_1-\lambda_3-k(\lambda_2-\lambda_3)_+\ge0,
 \qquad p^2\mathcal D_h(A)\ge B\delta .
\]
Strict positivity gives rigidity, with $h(1)>h(2)$ required if
compression is used. For instance at $d=3$ the potential
$h(s)=7(n-2s)/4+((n-2s)^2-n)/2$ has multipliers $7/4,1,0$
at levels one through three and zero thereafter. It gives $B=1/4$
without compression, although its first two gaps are $3/4$ and $1$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Finite Newton expansion of $h(n-s)$ gives
\[
 h(s)=\sum_{k=0}^n c_k\binom{n-s}{k},
 \qquad c_k=(-1)^k\Delta^kh(n-k)\ge0 .
\]
The $k$th kernel counts $k$-sets of matching coordinates. Expanding
the equality indicators $(1+x_i y_i)/2$ shows that its degree-$j$
multiplier is $2^{-k}\binom{n-j}{k-j}$. Here and below a binomial
coefficient outside its range is zero. Its first two differences satisfy
\[
 \lambda_j-\lambda_{j+1}=2^{-k}\binom{n-j-1}{k-j},\qquad
 \lambda_j-2\lambda_{j+1}+\lambda_{j+2}
       =2^{-k}\binom{n-j-2}{k-j}
\]
whenever the indices exist. The hypotheses of
Proposition~\ref{prop:cone} follow. If $h$ is nonconstant off
the diagonal, some $c_k>0$ with $1\le k<n$. This term gives both
$L(h)>0$ and $h(1)>h(2)$. The distance between independent uniform
points of a subcube has the law in \eqref{eq:main}, completing the
proof.
\end{proof}

The criterion strictly extends the class of completely monotone
potentials. For $n\ge4$, put $z=n-s$ and take
\[
 h(s)=z-\tfrac14\binom z2+\binom z3 .
\]
The increment in $z$ is $1-z/4+\binom z2>0$ for integer $z\ge0$,
but $\Delta^2h(n-2)=-1/4$. All multipliers above level three vanish,
$\lambda_3=1/8$, $\lambda_2-\lambda_3=(2n-7)/16$, and
$\lambda_1-2\lambda_2+\lambda_3=(8+(n-3)(n-5))/16>0$.
Thus the comparison and rigidity still hold.

\section{Dimension-free stability}

Write $b(A)=\min_{C\in\Cubes_d}\mu(A\triangle C)/p$.
For $n\ge d$ the mean distance in $A$ exceeds that in a subcube by
\[
 \en_{s\mapsto s}(A)-(n-d)/2
    =\frac{dp^2-W_1(A)}{2p^2}.
\]
Indeed the chance of disagreement in coordinate $i$ is
$(1-(\wh{\ind_A}(\{i\})/p)^2)/2$. Koegler's stability theorems
\cite[Theorems~1.5 and 9.7]{K} give
\begin{equation}\label{eq:meanstable}
 b(A)\le B_d\,\frac{dp^2-W_1(A)}{2p^2},
 \qquad B_3=66700,\quad B_4=750 .
\end{equation}
We will use the local forms of these estimates after compression
in both dimensions. The following argument transfers the estimate
through all compressions at once.

\begin{lemma}\label{lem:transfer}
Let $1\le d<n$, $p=2^{-d}$, $\mu(A)=p$, and let $A'$ be obtained
by coordinate compressions. If $h$ is nonincreasing and discretely
convex, $L(h)>0$ and $\mathcal D_h(A)\ge0$, then
\[
 b(A)\le\frac{\mathcal D_h(A)}{L(h)}+2^{d-1} b(A').
\]
\end{lemma}
\begin{proof}
Fix the coordinate set $I$ of a nearest subcube to $A'$, put
$m=n-d$, $M=2^d$, and write $f_u(y)=\ind_A(u,y)$ for inside words
$u\in\Omega_d$ and outside words $y\in\Omega_m$. Let
$g=\sum_u f_u$, $m_u=\E f_u$, so $\E g=\sum_u m_u=1$.
Use $g'$ for the corresponding count in $A'$. Compressions inside
$I$ preserve each count. A compression outside $I$ replaces the
two sets of inside words above paired outside points by their union
and intersection. The count sum is preserved and the sum of squares
cannot decrease. Thus $\Var g\le\Var g'$. The nearest subcube has
one word above each outside point, so $\E|g'-1|\le b(A')$.
Since $0\le g'\le M$ and the two parts of $g'-1$ have equal means,
\begin{equation}\label{eq:variance}
 \Var g\le (M-1)\E(g'-1)_++\E(1-g')_+
       \le (M/2)b(A').
\end{equation}

Put $J(s)=h(s)-h(s+1)$, $H(s)=h(s+1)$.
For distinct inside words the potential is at most $H$ applied
to the outside distance. Equal inside words contribute $H+J$.
Consequently, with normalized inner products on $\Omega_m$,
\[
 \en_h(A)\le\langle g,T_Hg\rangle+
                   \sum_u\langle f_u,T_J f_u\rangle.
\]
The normalization follows from $|A|=2^m$. For a subcube fixing
$I$ this is equality with value $\lambda_0(H)+\lambda_0(J)$,
where the multipliers here are in dimension $m$.

Write $\gamma=\E J(1+Z)$ for $Z\sim\Bin(m-1,1/2)$. For a
nonempty character, average first over one coordinate in its support.
The two possible distances are $Z$ and $Z+1$. Since $J$ is
nonnegative and nonincreasing, this bounds each nonconstant
multiplier of $J$ in modulus by
$\E[J(Z)-J(Z+1)]/2=\lambda_0(J)-\gamma$.
For $H$ the same calculation gives the bound $\gamma/2$.
Also in dimension $n$, averaging over the first two coordinates
in $\lambda_1(h)-\lambda_2(h)$ gives
\[
 L(h)=\tfrac12\E J(1+\Bin(n-2,1/2))\le\gamma/2,
\]
where the inequality follows by adding $d-1$ independent bits.
Using $\sum_u\Var f_u=1-\sum_u m_u^2$ now gives
\[
 \mathcal D_h(A)\ge
 \gamma\left(1-\sum_u m_u^2-\tfrac12\Var g\right).
\]
Finally, $b(A)\le2(1-\max_u m_u)\le2(1-\sum_u m_u^2)$
by choosing the most frequent inside word. Apply \eqref{eq:variance}
and $2\mathcal D_h(A)/\gamma\le\mathcal D_h(A)/L(h)$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:stab}]
A completely monotone $h$ satisfies the shape conditions of
Lemma~\ref{lem:transfer}. If $n=d$ the set is a singleton. Otherwise
put $t=\mathcal D_h(A)/L(h)$ and compress in both dimensions.
As $0\le\lambda_2-\lambda_3\le L(h)$, the wider criterion gives
$B\ge(2-k)L(h)$. Thus the mean-distance excess $e'$ of $A'$ is
at most $\alpha_d t$, where
$\alpha_3=23/44$ and $\alpha_4=375/476$.
Also $b(A)\le2(1-p)$ by partitioning the cube into parallel subcubes
and taking one with at least average overlap.

In codimension three, if $\alpha_3t<1/33350$,
\cite[Theorem~9.7]{K} gives $b(A')\le333.5e'$. By
Lemma~\ref{lem:transfer}, $b(A)\le(1+4\cdot333.5\alpha_3)t\le699t$.
Otherwise $b(A)\le(7/4)33350\alpha_3t\le30508t$.
In codimension four, if $\alpha_4t<1/375$, \cite[Theorem~1.5]{K}
gives $b(A')\le20e'$, so $b(A)\le(1+8\cdot20\alpha_4)t\le128t$.
Otherwise $b(A)\le(15/8)375\alpha_4t\le554t$.
At $t=0$ use the equality case of Theorem~\ref{thm:main}.
\end{proof}

\section{A quadratic characteristic function}\label{sec:quadratic}

We turn to Lemma~\ref{lem:quadratic}. Throughout its proof all
terminating decimals denote exact rational numbers. Let
\[
 R_i=\sum_{j\ne i}b_{ij}^2,\qquad H=\sum_iR_i=2V\ge12,
 \qquad \phi=\E e^{\ii\pi Q/4}.
\]
Delete zero rows and the corresponding columns. We use two
estimates. If some row has $R_i\ge9/5$, averaging over $X_i$
first gives
\[
 |\phi|\le\E\left|\cos\left(\frac{\pi}{4}
                  \sum_{j\ne i} b_{ij}X_j\right)\right|.
\]
Lemma~\ref{lem:large} below bounds this by $1/\sqrt2$.
When each row has smaller weight, a single conditioning step need
not give enough cancellation. In this case we average over a
random bipartition.

Choose a random subset $S$ by independent fair bits. Flipping
the signs in $S$ gives an independent copy of $X$. In the
difference of the two quadratic forms precisely the crossing
terms remain, each with a factor of two. Therefore
\[
 |\phi|^2=\E_S Z(S),\quad
 Z(S)=\E_X\exp\left(\frac{\ii\pi}{2}
                       \sum_{i\in S,\,j\notin S}b_{ij}X_iX_j\right).
\]
For $C$ one of the two classes $S,S^c$, put $T_i=\sum_{j\in C}R_j$
and $Y_i=|\cos((\pi/2)\sum_{j\notin C} b_{ij}X_j)|$ for $i\in C$.
For $C\ne\varnothing$, average over its signs first and apply
H\"older's inequality with exponents $T_i/R_i$. This gives
\[
 |Z(S)|\le \E_X\prod_{i\in C} Y_i
          \le \prod_{i\in C}(\E_X Y_i^{T_i/R_i})^{R_i/T_i}.
\]
Raise each nonempty class bound to the power $\sum_{i\in C}R_i/H$
and multiply. The powers sum to one. Weighted arithmetic--geometric
mean and averaging over $S$ yield
\begin{equation}\label{eq:twocolor}
 |\phi|^2\le \sum_i\frac{R_i}{H}\E_{S,X}Y_i^{T_i/R_i}.
\end{equation}

\begin{lemma}\label{lem:row}
Under the hypotheses of Lemma~\ref{lem:quadratic}, suppose
$0<R_i\le9/5$ for every remaining row and $H\ge12$.
Then
\begin{equation}\label{eq:row}
 \E_{S,X}Y_i^{T_i/R_i}\le
       \frac7{15}+\frac{\max_{j\ne i} b_{ij}^2}{10R_i}.
\end{equation}
\end{lemma}

The proof is in Sections~\ref{sec:moderate} and~\ref{sec:small}.
Substitution in \eqref{eq:twocolor} gives
$|\phi|^2\le7/15+4/(10H)\le1/2$, proving
Lemma~\ref{lem:quadratic} once the two row estimates are established.

\subsection{One large row}

\begin{lemma}\label{lem:large}
If $0\le c_j\le1$ and $r=\sum_j c_j^2\ge9/5$, then
$\E|\cos((\pi/4)\sum_j c_jX_j)|\le1/\sqrt2$.
\end{lemma}
\begin{proof}
Signs of coefficients can be absorbed into the $X_j$.
Set $C=\cos((\pi/2)\sum_j c_jX_j)$ and define
\[
 P=\prod_j\cos(\pi c_j/2),\qquad
 U=\prod_j\cos(\pi c_j),\qquad
 J=\prod_j\cos(3\pi c_j/2).
\]
Our goal is $\E\sqrt{1+C}\le1$. For $-1\le x\le1$,
\[
 \sqrt{1+x}\le 1+\frac{x}{2}-\frac{3-2\sqrt2}{2}x^2,\qquad
 \sqrt{1+x}\le 1+\frac{x}{2}-\frac{x^2}{8}+\frac{x^3}{16}.
\]
The first follows by rationalizing $1+x/2-\sqrt{1+x}$ and
bounding the denominator at $x=1$. The second follows from
the sign of the fourth derivative and continuity at $-1$.
Since $\E C=P$, $\E C^2=(1+U)/2$ and $\E C^3=(3P+J)/4$,
it suffices to verify one of the following two inequalities.
\begin{equation}\label{eq:tests}
 P\le .0857(1+U)
 \qquad\text{or}\qquad
 35P+J\le4(1+U).
\end{equation}

We first prove
\begin{equation}\label{eq:cos}
 P\le e^{-\pi^2r/8},\qquad
 P|U|^{.1}\le e^{-1.69r},\qquad
 P|J|^{.03}\le e^{-1.42r}.
\end{equation}
The first bound follows from $\cos t\le e^{-t^2/2}$ for
$|t|\le\pi/2$, by integrating $\tan t\ge t$ on $[0,\pi/2)$.
For the others use the polynomial
\[
 \ell(x)=\frac{t^2}{2}+\frac{t^4}{12}+\frac{t^6}{45}
                +\frac{17t^8}{2520},\qquad t=3.141x/2.
\]
For $0\le x<1$ it is a lower bound on $-\log\cos(\pi x/2)$.
Indeed, starting with $\tan t\ge t$ and integrating
$\tan'=1+\tan^2$ repeatedly gives the lower polynomial
$t+t^3/3+2t^5/15+17t^7/315$ for $\tan t$. Integrate once more
and use $3.141<\pi$. For $(k,\alpha,\beta)=(2,1.69,.1)$ and
$(3,1.42,.03)$ we need
\begin{equation}\label{eq:scalar}
 \ell(x)+\beta\ell(\dist(kx,2\Z))-\alpha x^2\ge0
                  \quad(0\le x\le1).
\end{equation}
On $[0,1/k]$ the quadratic terms suffice. On $[1/k,1]$
the second polynomial is $\ell(2-kx)$ by evenness.
Here is the finite rational check used in the first certificate.
Divide this interval into eight equal parts. On each write the
left side, after the increasing affine change from $[0,1]$,
as $\sum_{j=0}^8p_j u^j$. For each $l=0,\ldots,8$ the number
\[
            \sum_{j=0}^l p_j\binom lj\big/\binom8j
\]
is positive. These are its coefficients in the nonnegative basis
$\binom8l u^l(1-u)^{8-l}$, by the binomial theorem. This verifies
\eqref{eq:scalar} with $2\cdot8\cdot9$ rational comparisons.
Applying it to the individual cosine factors, including zero
factors by continuity, gives \eqref{eq:cos}.

If $U\ge-.02$ and $J\le.1$, then
$35e^{-\pi^2(1.8)/8}+.1<4(.98)$ gives the second test
of \eqref{eq:tests}. If $U\ge-.02$ and $J>.1$, use instead
$P\le e^{-1.42(1.8)}10^{.03}<.0857(.98)$.
If $-.36\le U<-.02$, put $s=-U$. Then
\[
 P\le e^{-1.69(1.8)}s^{-.1}\le .0857(1-s).
\]
The second inequality follows by convexity of the left side
and checking $s=.02,.36$.

Finally let $U<-.36$. An odd number of $c_j$ exceed $1/2$.
If there were only one, the remaining factors would give
$|U|\le e^{-\pi^2(r-1)/2}<.36$. Choose three such indices and
let $z$ be the geometric mean of their $|\cos(\pi c_j)|$.
Then $z^3\ge |U|>.36$, so $z>.7113$. If $z=1$, then $P=0$.
Otherwise apply arithmetic--geometric mean to the three squared
factors $\cos^2(\pi c_j/2)=(1-|\cos(\pi c_j)|)/2$ to get
\[
 \frac{P}{1+U}\le
 \frac{((1-z)/2)^{3/2}}{1-z^3}
 =\frac{\sqrt{1-z}}{2\sqrt2(1+z+z^2)}<.0857 .
\]
The last expression decreases with $z$. This proves the first
test and completes the lemma.
\end{proof}

\section{Rows of weight between one and nine fifths}\label{sec:moderate}

Fix $i$ in Lemma~\ref{lem:row} and abbreviate
$r=R_i$, $c_j=b_{ij}$ for $j\ne i$, $a=\max_j|c_j|$ and
$w=a^2/r$. Conditional on the color of $i$, let $\eta_j$ indicate
that $j$ has the same color as $i$. These are independent fair bits
independent of the signs. Then
\[
 T=T_i=r+\sum_{j\ne i}R_j\eta_j,\qquad
 Y=Y_i=\left|\cos\left(\frac{\pi}{2}
               \sum_{j\ne i}c_j(1-\eta_j)X_j\right)\right|.
\]
The two variables are dependent. We bound the effect of the random
exponent before averaging either variable.

\subsection{Comparison with an even moment}

For $v>0$ let $\psi(v)=\sup_{0\le x\le1}(x^v-x)$ and put
$\psi(0)=1$. The function is convex and nonincreasing, as is each
function in the supremum for $0<x\le1$. Maximizing over $x$ gives
\[
 \psi(v)=
 \begin{cases}
 (1-v)v^{v/(1-v)} & (0<v<1),\\
 0 & (v\ge1).
 \end{cases}
\]
For any positive integer $k$ the pointwise comparison at $x=Y^{2k}$
gives
\begin{equation}\label{eq:penalty}
 \E Y^{T/r}\le \E Y^{2k}+\E\psi(T/(2kr)).
\end{equation}
To bound the second term we may decrease the other weights $R_j$
until their sum is $12-r$. We may then concentrate them up to
the cap $9/5$. Indeed, condition on all but two bits. For two
weights with fixed sum only the two outcomes with a single success
vary. The sum of their contributions is convex and symmetric in
the split of the weight, hence maximal at an endpoint of the
allowed interval. Continuing leaves at most one weight strictly
between zero and the cap. Consequently the penalty in
\eqref{eq:penalty} is at most
\begin{equation}\label{eq:Dk}
 D_k(r)=\E\psi\left(\frac{r+1.8\,B+e\,b}{2kr}\right),
 \quad N=\left\lfloor\frac{12-r}{1.8}\right\rfloor,\quad
 e=12-r-1.8N,
\end{equation}
where $B\sim\Bin(N,1/2)$ and $b\sim\Bern(1/2)$ are independent.
For fixed $k$ this bound is nondecreasing in $r$. Couple the
sorted weights using the same bits and pad by zeros. Each weight
other than $r$, divided by $r$, is nonincreasing in $r$.

\subsection{Second and fourth moments}

Assume now $1\le r\le1.8$. For $0<v<1$ we use
\begin{equation}\label{eq:psibd}
 \psi(v)\le(1-v)e^{-2v/(1+v)}
 \le (1-v)\left(\sum_{j=0}^4
                   \frac{(2v/(1+v))^j}{j!}\right)^{-1}.
\end{equation}
The first inequality follows from $\log v\le2(v-1)/(v+1)$.
Substitution at the right endpoints in \eqref{eq:Dk} gives
$D_1(r)<.0051$ and
\[
 \begin{array}{c|cccc}
 r &[1,1.2]&[1.2,1.4]&[1.4,1.6]&[1.6,1.8]\\ \hline
 \text{upper bound on }D_2(r)&.0242&.0387&.0509&.0664
 \end{array}
\]
Write $P=\prod_j\cos(\pi c_j/2)$ and $U=\prod_j\cos(\pi c_j)$.
Each $(1-\eta_j)X_j$ has characteristic function $\cos^2(t/2)$.
Using the double-angle formula twice gives
\begin{equation}\label{eq:moments}
 \E Y^2=\tfrac12+\tfrac12P^2,\qquad
 \E Y^4=\tfrac38+\tfrac12P^2+\tfrac18 U^2.
\end{equation}

For $w\ge.63$ or for $r\ge1.4$ and $w\ge.475$, use $k=1$.
Keeping a largest factor gives
\[
 P^2\le e^{-\pi^2(r-a^2)/4}\cos^2(\pi a/2).
\]
This expression decreases in $r$ and in $a$, using $\tan t\ge t$.
For each of the lower bounds $(r_0,w_0,a_0)=(1,.63,.793)$ and
$(1.4,.475,.815)$ we have $a_0^2\le r_0w_0$ and
\[
 \tfrac12+.0051+
 \tfrac12 e^{-\pi^2(r_0-a_0^2)/4}\bigl(\pi(1-a_0)/2\bigr)^2
 < \tfrac7{15}+w_0/10 .
\]
Thus \eqref{eq:row} holds in both regions.

In the remaining region use $k=2$. On each interval of the table the left endpoint
in $P^2\le e^{-\pi^2 r/4}$ gives $P^2/2+D_2(r)<.077$.
If $w\ge.475$ and $r\le1.4$ this improves to $.060$ by including
the factor $e^{-\pi^4(.475)^2/96}$ from the quartic term of the
logarithmic cosine bound at $a$.

Put $M=\sum_j\dist(c_j,\Z)^2$, so $U^2\le e^{-\pi^2M}$. If $l$
entries have modulus greater than $1/2$, then $0\le l\le7$ and
\[
 M=r+l-2\sum_{|c_j|>1/2}|c_j|
 \ \ge\ r+l-2\min(l\sqrt{rw},\sqrt{lr}).
\]
The resulting lower bounds $m_0$ on $M$ and the bounds $b_0$ on $P^2/2+D_2(r)$ are as follows.
\[
 \begin{array}{c|ccc}
 {[w_0,w_1]}& r\le r_1&m_0&b_0\\\hline
 {[0,.25]}&1.8&.43&.077\\
 {[.25,.4]}&1.8&.15&.077\\
 {[.4,.475]}&1.8&.10&.077\\
 {[.475,.63]}&1.4&.053&.060
 \end{array}
\]
To check the third
column, use $w=w_1$. For $l=0$ use $M\ge1$. When $lw_1<1$
the quadratic in $\sqrt r$ is bounded below by $l-l^2w_1$.
If this is insufficient, then $l^2w_1\ge r_1$ and the minimum is
at $r_1$. When $lw_1\ge1$ one has $l\ge r_1$ in these rows and
the minimum is again at $r_1$. Squaring the endpoint comparisons
uses only rational arithmetic. In all four rows,
\[
       3/8+b_0+e^{-\pi^2m_0}/8<7/15+w_0/10 .
\]
Together with \eqref{eq:penalty} and \eqref{eq:moments} this proves
Lemma~\ref{lem:row} for $1\le r\le1.8$.

\section{Rows of weight at most one}\label{sec:small}

Assume $0<r\le1$. Now $N=6$ in \eqref{eq:Dk}, so
\begin{equation}\label{eq:smallpen}
 D_k(r)=\frac1{128}\sum_{j=0}^6\binom6j
  \left[\psi\left(\frac{r+9j/5}{2kr}\right)
       +\psi\left(\frac{6/5+9j/5}{2kr}\right)\right].
\end{equation}
We choose the moment order using $r$ alone.

\subsection{A reduction to one scalar coefficient}

Let $N_k$ have distribution $\Bin(2k,1/2)-k$. Expanding the
even power of the cosine gives
\[
 \E Y^{2k}=\E_{N_k}\prod_{j\ne i}\cos^2(\pi N_k c_j/2).
\]
Omit zero entries and let $u_j=|c_j|/\sqrt r$. Since $\sum u_j^2=1$,
weighted arithmetic--geometric mean gives
\[
 \E Y^{2k}\le\sum_j u_j^2 F_k(r,u_j),\qquad
 F_k(r,u)=\E\left|\cos\left(\frac{\pi}{2} N_k\sqrt r\,u\right)
                                                 \right|^{2/u^2}.
\]
It suffices to find one $k$ for each $r$ such that for all $0<u\le1$,
\begin{equation}\label{eq:goal}
              F_k(r,u)+D_k(r)<7/15+u^2/10.
\end{equation}
Indeed, summing with weights $u_j^2$ and using
$\sum u_j^4\le\max_j u_j^2=w$ proves \eqref{eq:row}.

Let $s=u^2$, $x=\sqrt r$, $\lambda=\pi^2/4$ and
$\omega=\min(1,1/s-1)$. For $0\le y\le1$,
$y^{1/s}\le(1-\omega)y+\omega y^2$ by convexity in the
exponent on $[1,2]$ and monotonicity thereafter.
Apply this to $y=\cos^2(\pi N_kxu/2)$.
The identity $\E\cos(tN_k)=\cos^{2k}(t/2)$ yields
\begin{align}
 F_k(r,u)
 &\le\frac{1+\cos^{2k}(\pi xu/2)}2
            -\frac{\omega}{8}\left(1-\cos^{2k}(\pi xu)\right)\notag\\
 &\le\frac{1+e^{-\lambda k r s}}2
       -\frac{\omega}{8}
         \left(1-e^{-4\lambda k\min(xu,1-xu)^2}\right).
                                               \label{eq:secant}
\end{align}
Here we used $|\cos t|\le\exp(-\dist(t,\pi\Z)^2/2)$. The same
inequality applied before averaging gives the complementary bound
\begin{equation}\label{eq:gauss}
 F_k(r,u)\le\E\exp\bigl(-\lambda\dist(N_kx,(2/u)\Z)^2\bigr).
\end{equation}

\subsection{The interval \texorpdfstring{$0<r\le1/4$}{0 < r <= 1/4}}

Choose $k=\lceil2/r\rceil$. Then $k\ge8$, $2\le kr\le9/4$.
In \eqref{eq:smallpen} replace denominators by $9/2$ and drop $r$
from the first numerator. The only arguments below one are now
$0,4/15,2/5,2/3,4/5$. The formula for $\psi$, or raising rational
bounds to the corresponding denominator powers, gives upper bounds
$1,.46,.33,.15,.082$ respectively. Hence
\begin{equation}\label{eq:pen044}
 D_k(r)\le(1+.46+6(.33+.15)+15(.082))/128<.044 .
\end{equation}

For $s\le1/2$ we use \eqref{eq:gauss}. The masses
$p_a=\Pr(N_k=a)$ satisfy
\[
           p_a\le(\pi k)^{-1/2} e^{-a^2/(k+1/2)}.
\]
Indeed $p_0=(2/\pi)\int_0^{\pi/2}\cos^{2k}t\,\dd t
\le1/\sqrt{\pi k}$ by Gaussian integration. For $1\le a\le k$
use $p_a/p_{a-1}=(k+1-a)/(k+a)$ and
$\log((1-y)/(1+y))\le-2y$ at $y=(a-1/2)/(k+1/2)$,
then use symmetry.

Put $c=1/(k+1/2)+\lambda r$,
$b=\pi^2/(1+\lambda(k+1/2)r)$ and
$\Theta(t)=\sum_{j\in\Z}e^{-tj^2}$. Bound the nearest Gaussian in
\eqref{eq:gauss} by the sum over all lattice translates.
Completing the square gives
\begin{align*}
 F_k(r,u)
 &\le\frac1{\sqrt{\pi k}}\sum_{a,j\in\Z}
       \exp\left(-\frac{a^2}{k+1/2}-\lambda(ax-2j/u)^2\right)\\
 &\le\frac1{\sqrt{kc}}\,\Theta(\pi^2/c)\Theta(b/s).
\end{align*}
For the last step, the quadratic in $a$ has leading coefficient $c$
and minimum $bj^2/s$. The sum of the shifted Gaussians in $a$
is at most $\sqrt{\pi/c}\,\Theta(\pi^2/c)$. To see this,
the periodic function $\sum_{a\in\Z} e^{-c(a-y)^2}$ has Fourier
coefficients $\sqrt{\pi/c}\,e^{-\pi^2 j^2/c}$ by integration over
the real line. Its absolutely convergent series is maximal at $y=0$.

Here $kc\ge 8/(8+1/2)+2\lambda$,
$c\le1/(8+1/2)+\lambda/4$ and $(k+1/2)r\le19/8$.
Thus $(kc)^{-1/2}<.413$, $\pi^2/c>13$ and $b>1.43$.
Since $j^2\ge1+3(j-1)$ for $j\ge1$,
$\Theta(t)\le1+2e^{-t}/(1-e^{-3t})$. It follows that
\[
       F_k(r,u)<.414+.829e^{-1.43/s}\le .414+.096s .
\]
Indeed $e^{-1.43/s}/s$ increases up to $s=1/2$ and
$2(.829)e^{-2.86}<.096$. Together with \eqref{eq:pen044}
this proves \eqref{eq:goal} on this interval.

For $1/2\le s\le1$ use \eqref{eq:secant}. We have $xu\le1/2$
and $\lambda kr>4.93$, so the subtracted term in \eqref{eq:secant} is at least
$.124\omega$. Convexity and the two endpoints
give $e^{-4.93s}/2\le.082-.078s$. Consequently
\[
 F_k(r,u)+D_k(r)\le .750-.078s-.124/s<7/15+s/10,
\]
where $.178s+.124/s\ge2\sqrt{.178\cdot.124}>.750-7/15$.
This proves \eqref{eq:goal} for $0<r\le1/4$.

\subsection{The interval \texorpdfstring{$1/4\le r\le1$}{1/4 <= r <= 1}}

Choose $k$ nearest to $2/r$, permitting either choice at a tie.
Then $2\le k\le8$ and
\[
          \frac4{2k+1}\le r\le\frac4{2k-1}.
\]
Here is the second rational certificate, specified in full to make
the finite step independently reproducible. Work in the variables
$(x,u)=(\sqrt r,u)$ and put $G=10^8$. For $k=2,\ldots,8$
start with the rectangle $[x_0,x_1]\times[0,1]$, where
\[
 x_0=\max\left(\tfrac12,\frac{\lfloor G\sqrt{4/(2k+1)}\rfloor}{G}\right),
 \quad
 x_1=\min\left(1,\frac{\lfloor G\sqrt{4/(2k-1)}\rfloor+1}{G}\right).
\]
Integer square roots after flooring the squared argument compute
these endpoints exactly. For any current rectangle
$[x_0,x_1]\times[u_0,u_1]$ use the following upper bounds.
\begin{enumerate}
\item In \eqref{eq:smallpen} put $r=x_0^2$ in the numerator and
$r=x_1^2$ in each denominator. Use the first inequality in
\eqref{eq:psibd} below one and zero otherwise.
\item In \eqref{eq:secant} put $rs=(x_0u_0)^2$, bound
$\min(xu,1-xu)$ below by $\min(x_0u_0,1-x_1u_1)$ and use
$\omega=\min(1,u_1^{-2}-1)$.
\item In \eqref{eq:gauss}, for $a=|N_k|$ use as a lower bound
on the distance the minimum of $ax_0$ and the numbers
\[
 \max(0,\,ax_0-2j/u_0,\,2j/u_1-ax_1),
          \qquad 1\le j\le\lceil k/2\rceil .
\]
Omit the term involving $1/u_0$ at $u_0=0$. These are distances
between enclosing intervals, and $0\le axu/2\le k/2$ shows that
the list covers every possible nearest multiple. Use the exact
binomial probabilities $\binom{2k}{k+a}/4^k$, doubled for $a>0$.
\item Use $\lambda\ge123/50$ in both bounds. Replace every
$e^{-t}$, $t\ge0$, by $\lceil G(1+t/128)^{-128}\rceil/G$.
This rounds upward since $\log(1+t/128)\le t/128$. In
\eqref{eq:secant} the second exponential has nonnegative
coefficient after expansion.
\end{enumerate}
Take the smaller upper bound on $F_k$ and add the bound on $D_k$.
Accept the rectangle if this sum is strictly less than
$7/15+u_0^2/10$. Otherwise bisect the $x$ interval if
$4(x_1-x_0)\ge u_1-u_0$, and the $u$ interval otherwise.
Test both closed halves. At depth $24$ an unaccepted rectangle
would cause failure. All rectangles are accepted with counts
\[
 \begin{array}{c|rrrrrrr|r}
     k&2&3&4&5&6&7&8&\text{total}\\\hline
     \text{terminal rectangles}&15&22&13&12&11&11&6&90
 \end{array}
\]
The initial rectangles cover the full range, and each bound
holds throughout its rectangle. This finishes \eqref{eq:goal},
Lemma~\ref{lem:row} and the proof of Lemma~\ref{lem:quadratic}.

\section*{Verification and provenance}

We checked the Bernstein coefficients, large-row numerical
comparisons, both moderate-row moment estimates and the 90 rectangles
above by exact rational arithmetic. For exponential upper bounds use
$e^{-t}\le(\sum_{j=0}^{31}t^j/j!)^{-1}$ for $t\ge0$, with
$3.141<\pi<3.142$ and the direction of rounding chosen for each
factor. Clear fractional powers by raising positive quantities to
integer powers. These checks concern the quadratic estimate. The
Rademacher and mean-stability inputs are cited separately.

David LaPierre directed the research. AI systems contributed to the arguments and computational checks through Nousphere. Codex prepared
the manuscript with contributions from ChatGPT Pro and the Dots.
Separate Lean proofs cover optimality and equality at density $1/8$
and the deduction of the $1/16$ comparison from two explicit analytic
estimates. The full $1/16$ argument and the stability results rely
on the written proofs. No complete, independent human verification is claimed.

\end{document}